\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}

\title[Improved Bounds on Lifted Affine GHZ Cubes]{Improved Bounds on Lifted Affine GHZ Cubes via Parity-Section Energy Certificates}
\author{Justin Bronder}
\address{Corabo Inc., San Jose, CA, USA}
\email{bronder@corabo.com}
\date{January 1, 2027}

\begin{document}

\begin{abstract}
Grenfell recently bounded the number $C_d(S)$ of ordered affine $d$-cubes in the set $S \subseteq (\Z/4\Z)^{2n}$ of $M$ lifted winning question pairs of a classical $n$-round GHZ strategy by $M^{k+1} 2^{-\gamma(\log_2 M - 3n/2)_+}$, where $k = \lceil \log_2(d+1) \rceil$ and $\gamma = 24891/729773 \approx 0.0341$. We establish a complete all-dimension dichotomy for arbitrary partial parity sections $S \subseteq (\Z/4\Z)^N$ of cardinality $M$: a universal power saving below $M^{k+1}$ holds if and only if $d \ne 2^k - 1$. In the disjoint-mask window $2^{k-1} \le d \le 3\cdot 2^{k-2} - 1$ ($k \ge 2$), the top two binary bit masks form an additive quadruple in $(\Z/4\Z)^{2n}$, giving $C_d(S) \le M^{k-2}\min(M^{5/2} 2^{n/3}, M^{52/19})$ (crossover $\log_2 M = (38/27)n$; saving $(5/12)n$ bits at $\log_2 M = (3/2)n$ with slope $1/2$). For all remaining non-endpoint dimensions $3\cdot 2^{k-2} \le d \le 2^k - 2$ ($k \ge 3$, starting at $d = 6$), a slice-plus-vertex reduction and a per-set high-moment boosting recurrence yield $C_d(S) \le M^{k+1-\epsilon_k}$ with $\epsilon_k > 0$ independent of $N$ (in particular $C_6(S) \le M^{44217/11072}$, $\epsilon_3 = 71/11072$, $\epsilon_4 > 10^{-7}$, alongside a completely certificate-free elementary proof). Conversely, $\{0,1\}^m \times \{0\}^{2n-m}$ achieves $C_{2^k-1}(S) = M^{k+1}$ at every endpoint $d = 2^k - 1$, isolating GHZ winning-set compatibility as necessary to beat $M^{k+1}$ at $d = 3$ (and ruling out universal savings at dyadic sizes $M = 2^m \le 2^n$ even on genuine winning sets).
\end{abstract}

\maketitle

\section{Introduction}

In parallel repetition of the three-player GHZ game~\cite{BKM22}, deterministic strategies on $n$ rounds lift naturally from $\F_2^{2n}$ to $(\Z/4\Z)^{2n}$ via digit representatives: for a set $P \subseteq \F_2^{2n}$ of $M = |P|$ winning question pairs of a fixed strategy $(f, g, h)$, Grenfell~\cite[Section~6]{GrenfellAffine26} considers the lifted set
\[
  S := \bigl\{(x + 2f(x),\, y + 2g(y)) : (x, y) \in P\bigr\} \subseteq (\Z/4\Z)^{2n},
\]
and observes that only injectivity of the modulo-$2$ reduction $\pi_2 : S \to \F_2^{2n}$ matters for reconstructing affine $d$-cubes from $k := \lceil \log_2(d+1) \rceil$ binary bit masks. Combining that reconstruction with his binary additive-energy bound $E(P) \le M^3 2^{-\gamma(\log_2 M - 3n/2)_+}$ (where $\gamma = 24891/729773$ under Liao's inequality~\cite{Liao24} with Grenfell's parameter $\lambda = 99564/551569$), Grenfell~\cite[Corollary~6]{GrenfellAffine26} obtains
\begin{equation}\label{eq:grenfell-cor6}
  C_d(S) \le M^{k+1}\, 2^{-\gamma(\log_2 M - 3n/2)_+} \qquad (d \ge 2),
\end{equation}
where $C_d(S)$ denotes the number of ordered affine $d$-cubes $(b, v_1, \dots, v_d) \in ((\Z/4\Z)^{2n})^{d+1}$ (with repetitions allowed) whose $2^d$ vertices $w(I) := b + \sum_{j \in I} v_j$ ($I \subseteq [d]$) all lie in $S$.

A set $S \subseteq (\Z/4\Z)^N$ on which $\pi_2|_S : S \to (\Z/2\Z)^N$ is injective is a \emph{partial parity section} (a \emph{full parity section} when $|S| = 2^N$). In our companion work~\cite{BronderZ426}, we certified pure-Shannon entropy identities on the seven-pair coupling $Q_7$ over $(\Z/4\Z)^N$ bounding the $L^r$ difference energies $E_r(S)$ of full parity sections (for $r = 2, 3, 8$) and proved the sharp two-copy zero-sum inequality $6J \le 11P_3 + 13A_3$. This note establishes a complete all-dimension dichotomy for $C_d(S)$ on arbitrary partial parity sections:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item retaining the individual capacity terms in our $Q_7$ certificates immediately yields explicit partial-section upper bounds on $E_2(S)$, $E_3(S)$, and $E_8(S)$ for \emph{every} cardinality $M = |S| \le 2^N$, without uniformity or density hypotheses on $\pi_2(S)$;
  \item in the disjoint-mask dimension window $2^{k-1} \le d \le 3\cdot 2^{k-2} - 1$ ($k \ge 2$), the top two binary bit masks form an additive quadruple in $(\Z/4\Z)^{2n}$, giving $C_d(S) \le M^{k-2} E_2(S)$ and strictly sharpening~\eqref{eq:grenfell-cor6} for all $M \ge 2$;
  \item while pigeonhole blocks any disjoint-pair $k$-mask reduction for $3\cdot 2^{k-2} \le d \le 2^k - 2$ ($k \ge 3$, starting at $d = 6$), replacing the missing mask by a difference slice $S_z = S \cap (S - z)$ and a single extra vertex $w(T) \in S_z$ combines with a per-set high-moment boosting recurrence to yield a universal ambient-dimension-free power saving $C_d(S) \le M^{k + 1 - \epsilon_k}$ ($\epsilon_k > 0$) across \emph{every} non-endpoint dimension $2^{k-1} \le d \le 2^k - 2$ (including a completely certificate-free elementary proof); and
  \item at every Boolean-cube endpoint $d = 2^k - 1$ ($d = 3, 7, 15, \dots$), the embedded Boolean cubes $\{0,1\}^m \times \{0\}^{2n-m}$ saturate the trivial ceiling $C_{2^k - 1}(S) = M^{k+1}$ identically.
\end{enumerate}

\subsection{Main Results and Reader's Guide}

Throughout, all logarithms and Shannon entropies are in base~$2$, and for any finite subset $S$ of a finite abelian group $G$ we write $S_z := S \cap (S - z)$, $r_S(z) := |S_z| = |\{(x,y) \in S^2 : y - x = z\}|$, and $E_p(S) := \sum_{z \in G} r_S(z)^p$ ($p > 0$).

\begin{theorem}[Partial Parity-Section Energies]\label{thm:partial-energies}
Let $N \ge 1$ and let $S \subseteq (\Z/4\Z)^N$ be any nonempty partial parity section of cardinality $M = |S|$. Conditional on the three verified pure-Shannon $Q_7$ identities~\eqref{eq:q7-k2-cap}, \eqref{eq:q7-k3-cap}, and~\eqref{eq:q7-k8-cap},
\begin{equation}\label{eq:partial-e2-e3}
  E_3(S) \le M^{66/19},\;\; E_8(S) \le M^{33/4},\;\;
  E_2(S) \le \min\!\bigl(M^{5/2}\, 2^{N/6},\, M^{52/19}\bigr).
\end{equation}
In Grenfell's lifted GHZ ambient group $(\Z/4\Z)^{2n}$ ($N = 2n$),
\begin{equation}\label{eq:partial-e2-ghz}
  E_2(S) \le \min\!\bigl(M^{5/2}\, 2^{n/3},\; M^{52/19}\bigr),
\end{equation}
with exact regime crossover at $\log_2 M = \frac{38}{27} n$: the $M^{5/2} 2^{n/3}$ bound is strictly stronger for $\log_2 M > \frac{38}{27} n$ and the ambient-dimension-free $M^{52/19}$ bound is strictly stronger for $\log_2 M < \frac{38}{27} n$.
\end{theorem}

\begin{theorem}[Lifted Affine $d$-Cubes in the Disjoint-Mask Window]\label{thm:lifted-cubes}
Let $S \subseteq (\Z/4\Z)^{2n}$ be a nonempty partial parity section of cardinality $M = |S|$, let $d \ge 2$, and set $k := \lceil \log_2(d+1) \rceil \ge 2$. Whenever
\begin{equation}\label{eq:dim-window}
  2^{k-1} \le d \le 3\cdot 2^{k-2} - 1
  \qquad (d \in \{2, 4, 5, 8, 9, 10, 11, 16, \dots, 23, \dots\}),
\end{equation}
the ordered affine $d$-cube count $C_d(S)$ in $(\Z/4\Z)^{2n}$ satisfies
\begin{equation}\label{eq:cube-bound}
  C_d(S) \le M^{k-2} E_2(S)
  \le M^{k-2} \min\!\bigl(M^{5/2}\, 2^{n/3},\; M^{52/19}\bigr),
\end{equation}
with equality $C_2(S) = E_2(S)$ at $d = 2$. Relative to $M^{k+1}$,~\eqref{eq:cube-bound} saves $\max\!\bigl(\frac{1}{2}\log_2 M - \frac{n}{3},\, \frac{5}{19}\log_2 M\bigr)$ bits. In particular, at $\log_2 M = \frac{3}{2} n$,~\eqref{eq:cube-bound} saves $\frac{5}{12} n$ bits (versus $0$ in~\eqref{eq:grenfell-cor6}), and for $\log_2 M \ge \frac{3}{2} n$ its saving grows with slope $\frac{1}{2}$ (versus $\gamma = \frac{24891}{729773} \approx 0.0341$ under Liao~\cite{Liao24} or $\approx 0.0443$ under Song--Yue~\cite{SongYue26} in~\cite{GrenfellAffine26}).
\end{theorem}

\begin{theorem}[Window Sharpness and Endpoint Obstruction at $d = 2^k - 1$]\label{thm:sharpness-endpoint}
\leavevmode
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \emph{Pigeonhole sharpness of the disjoint-mask method.} Let $k \ge 2$ and let $B_0, \dots, B_{k-1} \subseteq [d]$ cover and separate $[d]$. If $B_r \cap B_s = \varnothing$ for some $r \ne s$, then $d \le 3\cdot 2^{k-2} - 1$.
  \item \emph{Exact Boolean-cube endpoint obstruction.} For every $m \ge 1$ and $d \ge 1$, the partial parity section $S_{m,2n} := \{0,1\}^m \times \{0\}^{2n-m} \subseteq (\Z/4\Z)^{2n}$ ($m \le 2n$) has cardinality $M = 2^m$ and exact ordered affine $d$-cube count
  \begin{equation}\label{eq:bool-cube-count}
    C_d(S_{m,2n}) = [2(d+1)]^m.
  \end{equation}
  In particular, at every endpoint $d = 2^k - 1$ ($k \ge 2$, starting at $d = 3$; and also at $d = 1$ for $k = 1$), $C_{2^k - 1}(S_{m,2n}) = (2^{k+1})^m = M^{k+1}$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Complete All-Dimension Non-Endpoint Saving]\label{thm:all-non-endpoint}
For every fixed integer $k \ge 2$, there exists a constant $\epsilon_k > 0$ (independent of the ambient dimension $N$) such that for every $N \ge 1$, every nonempty partial parity section $S \subseteq (\Z/4\Z)^N$ of cardinality $M = |S|$, and every dimension $d$ in the full non-endpoint range
\begin{equation}\label{eq:full-non-endpoint}
  2^{k-1} \le d \le 2^k - 2,
\end{equation}
the ordered affine $d$-cube count satisfies
\begin{equation}\label{eq:all-non-endpoint-bound}
  C_d(S) \le M^{k + 1 - \epsilon_k}.
\end{equation}
Specifically:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \emph{Quantitative bounds (conditional on the verified sheared $Q_7$ certificates~\eqref{eq:q7-k3-cap}, \eqref{eq:q7-k8-cap} and the two-copy inequality $6J \le 11P_3 + 13A_3$ of~\cite[Theorem~2.5]{BronderZ426}).} One may take $\epsilon_2 = \frac{5}{19}$, $\epsilon_3 = \frac{71}{11072}$ (yielding $C_6(S) \le M^{44217/11072}$, with the immediate one-shot bound $C_6(S) \le M^{4 - 1/400}$ requiring no iteration), and $\epsilon_4 > 10^{-7}$.
  \item \emph{Certificate-free elementary proof.} Using only elementary Shannon inequalities (Section~\ref{sec:elem-proof}),~\eqref{eq:all-non-endpoint-bound} holds unconditionally for every $k \ge 2$ with $\epsilon_2 = \frac{1}{4}$ and $\epsilon_3 = \frac{28973}{21301913}$.
\end{enumerate}
\end{theorem}

\begin{table}[t]
\centering
\caption{Comparison of lower bounds on $\log_2(M^{k+1}/C_d(S))$ (guaranteed bits saved below $M^{k+1}$) for lifted parity sections $S \subseteq (\Z/4\Z)^{2n}$ of size $M$ across all dimensions $d \ge 2$ ($k = \lceil\log_2(d+1)\rceil$).}
\label{tab:regimes}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.25\textwidth} >{\raggedright\arraybackslash}p{0.28\textwidth} >{\raggedright\arraybackslash}p{0.35\textwidth}@{}}
\toprule
Regime & Grenfell~\cite[Cor.~6]{GrenfellAffine26} (GHZ win sets) & Present Work (Theorems~\ref{thm:lifted-cubes}--\ref{thm:all-non-endpoint}) \\
\midrule
$0 < \log_2 M \le \frac{38}{27}n$, $d$ in~\eqref{eq:dim-window} & $0$ bits & $\frac{5}{19}\log_2 M$ bits (ambient-$n$ free, via $E_3 \le M^{66/19}$) \\
$\frac{38}{27}n \le \log_2 M \le \frac{3}{2}n$, $d$ in~\eqref{eq:dim-window} & $0$ bits & $\frac{1}{2}\log_2 M - \frac{1}{3}n$ bits ($\frac{10}{27}n$ to $\frac{5}{12}n$ bits) \\
$\frac{3}{2}n \le \log_2 M \le 2n$, $d$ in~\eqref{eq:dim-window} & $\gamma\bigl(\log_2 M - \frac{3}{2}n\bigr)$ ($\gamma \approx 0.0341$) & $\frac{1}{2}\log_2 M - \frac{1}{3}n$ bits ($\frac{5}{12}n$ to $\frac{2}{3}n$ bits; slope $\frac{1}{2}$) \\
$3\cdot 2^{k-2} \le d \le 2^k - 2$ ($d = 6, 12, 13, 14, \dots$) & $\gamma\bigl(\log_2 M - \frac{3}{2}n\bigr)_+$ & $\epsilon_k \log_2 M$ bits ($\epsilon_3 = \frac{71}{11072}$, $\epsilon_4 > 10^{-7}$; $n$-free) \\
Endpoint $d = 2^k - 1$ ($d = 3, 7, 15, \dots$) & $\gamma\bigl(\log_2 M - \frac{3}{2}n\bigr)_+$ (uses GHZ win set) & $0$ bits for general parity sections ($S_{m,2n}$ hits $M^{k+1}$) \\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Verification split and scope boundaries.}
All proofs in Sections~\ref{sec:cubes}, \ref{sec:sharpness}, and~\ref{sec:all-non-endpoint} (including the certificate-free Theorem~\ref{thm:all-non-endpoint}(b)) and the algebraic reductions in Section~\ref{sec:energies} are hand-checkable. Zero-import Lean~4.37.1 (\nolinkurl{lean/LiftedGhzCubes.lean}, $26$ exported theorems using only Lean's standard core axioms) formalizes the supporting algebraic, combinatorial, and cleared-denominator integer-arithmetic lemmas---specifically, Lemma~\ref{lem:cube-identities} on $\N$ representatives, top-two-bit disjointness and nonemptiness, Theorem~\ref{thm:sharpness-endpoint}(a) in full, the $1\mathrm{D}$ Boolean-cube step characterization, the crossover/saving integer inequalities, the slice-intersection and slice-disjointness identities, and the cleared-denominator moment-boosting algebra---while the injectivity of $\Phi$ and of the slice-plus-vertex map, singleton recovery, $C_d(S) \le M^{k-2} E_2(S)$, the $m$-dimensional product count $[2(d+1)]^m$, and the Hölder/entropy derivations are hand proofs supplemented by exact finite checks in \nolinkurl{verifiers/verify_lifted_ghz_cubes.py}. The three underlying $5$-variable pure-Shannon $Q_7$ linear-entropy identities~\eqref{eq:q7-k2-cap}, \eqref{eq:q7-k3-cap}, and~\eqref{eq:q7-k8-cap} are certified by the bundled pure-stdlib zero-float Howell-submodule and Pontryagin-meet verifier, not yet formalized end-to-end in Lean~4; the two-copy inequality $6J \le 11P_3 + 13A_3$ used in Section~\ref{sec:moment-boost} is formalized in Lean~4 in~\cite{BronderZ426} for $S_3$-symmetric subgroup polymatroids and extended to arbitrary asymmetric zero-sum triples on $(\Z/4\Z)^N$ by the hand $6$-fold independent tensor-product symmetrization step in Proposition~\ref{prop:moment-boost-6j}. Four strict scope boundaries apply:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item Theorems~\ref{thm:lifted-cubes} and~\ref{thm:all-non-endpoint} bound \emph{lifted} affine cubes in $(\Z/4\Z)^N$ and do \emph{not} improve Grenfell's binary quadruple bound~\cite[Theorem~5]{GrenfellAffine26} (perfect affine sources achieve $E(P) = M^3$ in $\F_2^{2n}$) or the unrestricted classical GHZ parallel-repetition exponent.
  \item Theorems~\ref{thm:partial-energies}, \ref{thm:lifted-cubes}, and~\ref{thm:all-non-endpoint} use only parity injectivity and no GHZ winning-set compatibility; hence sharpness on genuine GHZ winning sets is not claimed.
  \item In Theorem~\ref{thm:all-non-endpoint}, the saving $\epsilon_k > 0$ depends on $k$ and is neither uniform in $k$ nor optimized (for example $\epsilon_4 \approx 1.16 \times 10^{-7}$). In the non-window range $3\cdot 2^{k-2} \le d \le 2^k - 2$, Theorem~\ref{thm:all-non-endpoint} strictly beats~\eqref{eq:grenfell-cor6} throughout $0 < \log_2 M \le \frac{3}{2}n$ (where~\eqref{eq:grenfell-cor6} saves $0$ bits), whereas on genuine GHZ winning sets~\eqref{eq:grenfell-cor6} overtakes $\epsilon_k \log_2 M$ near $\log_2 M = 2n$ (above $\approx 1.847n$ at $d = 6$, and over most of $(\frac{3}{2}n, 2n]$ for $k \ge 4$).
  \item Theorem~\ref{thm:sharpness-endpoint}(b) rules out any universal saving below $M^{k+1}$ at $d = 2^k - 1$ (starting at $d = 3$) from parity injectivity alone. Writing $e(x, y) := f(x) + g(y) + h(x + y) + (x \vee y) \in \F_2^n$ (bitwise OR) for the $n$-round GHZ error vector of a strategy $(f, g, h)$~\cite{GrenfellAffine26}, for every dyadic size $M = 2^m$ with $m \le n$, $S_{m,2n}$ is itself a lifted subset of the wins ($e = 0$) of the deterministic strategy $f = g = 0$, $h(z) = z$ on $P = \{(x, 0) : x \in \{0,1\}^m \times \{0\}^{n-m}\}$ (since $e(x,0) = h(x) + (x \vee 0) = 0$). Hence no universal saving below $M^3$ at $d = 3$ is possible at dyadic sizes $M = 2^m \le 2^n$ even with the GHZ winning constraint, and beating $M^3$ above $2^n$ cannot be proved from parity injectivity alone and requires additional structure from $e(x,y) = 0$.
\end{enumerate}

\section{Partial Parity-Section Energy Certificates}\label{sec:energies}

Let $S \subseteq (\Z/4\Z)^N$ be a nonempty partial parity section of size $M = |S|$. Note that $-S = \{-y : y \in S\}$ is likewise a partial parity section of size $M$, since $-y \equiv y \pmod{2}$.

\subsection{The \texorpdfstring{$Q_7$}{Q7} coupling on partial supports}

Given any finitely supported random pair $(A, B)$ taking values in $S \times (-S)$, construct the $5$-tuple $(A, B, C, D, T)$ in $((\Z/4\Z)^N)^5$ by the three conditional-copy steps of~\cite[Section~3.2]{BronderZ426}:
\begin{align*}
  \textup{(CI1)}\quad & I(B; C \mid A) = 0, && (A, C) \sim (A, B), \\
  \textup{(CI2)}\quad & I(A; D \mid B, C) = 0, && (D, B, C) \sim (A, B, C), \\
  \textup{(CI3)}\quad & I(A, B; A', B' \mid A+B, C, D) = 0, && (A', B', C, D) \sim (A, B, C, D),
\end{align*}
and define the displacement $T := A' - A = B - B'$ (so $A' = A + T$ and $B' = B - T$). Because each conditional copy preserves the pair marginal, every one of the seven pairs
\[
  (A,B),\; (A,C),\; (D,B),\; (D,C),\; (A+T, B-T),\; (A+T, C),\; (D, B-T)
\]
remains supported inside $S \times (-S)$ with identical distribution to $(A, B)$. In particular, all $14$ coordinate variables $X_r \in S$ and $Y_r \in -S$ ($r = 1, \dots, 7$) satisfy the exact functional-dependency rules $2 X_r \to X_r$ and $2 Y_r \to Y_r$ (since $2z$ in $(\Z/4\Z)^N$ determines $z \bmod 2$, which determines $z \in S$ or $-S$ by parity injectivity). No extension to a full parity section and no uniformity assumption on $\pi_2(S)$ are required.

\begin{remark}[Resampled-pair formulation of \textup{(CI3)}]\label{rem:ci3}
Condition~\textup{(CI3)} asserts conditional independence of the \emph{resampled pair} $(A', B')$ from $(A, B)$ given $(A+B, C, D)$, which yields the exact entropy identity
\[
  H(A, B, C, D, T) = 2 H(A, B, C, D) - H(A+B, C, D)
\]
because $(A, B, T)$ and $(A, B, A', B')$ are in bijection on $\{A' + B' = A + B\}$. The stronger statement that $T = A' - A$ is conditionally independent of $(A, B)$ given $(A+B, C, D)$ is false in general and is never used in our certificates~\cite{BronderZ426}.
\end{remark}

\subsection{Variational identity and proof of Theorem~\ref{thm:partial-energies}}

For any real $p > 0$ and any finite set $S$ in a finite abelian group, the $p$-th difference energy $E_p(S) = \sum_z r_S(z)^p$ satisfies the exact entropy variational identity
\begin{equation}\label{eq:variational-ep}
  \log_2 E_p(S) \;=\; \max_{(X, Y) \in S^2} \bigl\{ H(Y - X) + p\, H(X \mid Y - X) \bigr\},
\end{equation}
where the maximum ranges over all joint laws on $S^2$. Indeed, for any joint law with difference marginal $\nu(z) = \Pr[Y - X = z]$, we have $H(X \mid Y - X = z) \le \log_2 r_S(z)$, so
\begin{align*}
  H(Y - X) + p\, H(X \mid Y - X)
  &\le \sum_z \nu(z) \log_2 \frac{r_S(z)^p}{\nu(z)} \\
  &\le \log_2 \sum_z r_S(z)^p = \log_2 E_p(S)
\end{align*}
by Jensen's inequality, with equality uniquely at the symmetric pair law
\begin{equation}\label{eq:max-pair-law}
  \Pr[(X, Y) = (x, y)] = \frac{r_S(y - x)^{p - 1}}{E_p(S)} \qquad (x, y \in S),
\end{equation}
which is invariant under $(X, Y) \mapsto (Y, X)$ because $r_S(-z) = r_S(z)$.

\begin{proof}[Proof of Theorem~\ref{thm:partial-energies}]
We verify the three bounds in turn.

\emph{Step 1: $E_2(S) \le M^{5/2} 2^{N/6}$.}
Take $(X, Y)$ with the maximizing $p = 2$ law~\eqref{eq:max-pair-law} and set $(A, B) := (X, -Y) \in S \times (-S)$. By~\eqref{eq:variational-ep}, $2 H(A, B) - H(A + B) = H(Y - X) + 2 H(X \mid Y - X) = \log_2 E_2(S)$.

Form the $Q_7$ coupling $(A, B, C, D, T)$ supported on $S \times (-S)$. Replaying the scale-$12$ pure-Shannon Howell-submodule certificate \nolinkurl{cert_q7_k2_8_3.json} (19 nonnegative inequalities, 20 symmetry/Markov equalities; Suite~1 of \nolinkurl{verify_lifted_ghz_cubes.py}) yields
\begin{equation}\label{eq:q7-k2-cap}
  12\bigl(2 H(A, B) - H(A + B)\bigr) \le 16 H(D) + 2 H(2D + 2T) + 7 H(B, C).
\end{equation}
Since $D \in S$ ($H(D) \le \log_2 M$), $(B, C) \in (-S)^2$ ($H(B, C) \le 2 \log_2 M$), and $2D + 2T \in 2(\Z/4\Z)^N \cong (\Z/2\Z)^N$ ($H(2D + 2T) \le N$), inequality~\eqref{eq:q7-k2-cap} gives $12 \log_2 E_2(S) \le 30 \log_2 M + 2N$, whence $E_2(S) \le M^{5/2} 2^{N/6}$ (and $E_2(S) \le M^{5/2} 2^{n/3}$ when $N = 2n$).

\emph{Step 2: $E_3(S) \le M^{66/19}$, $E_8(S) \le M^{33/4}$, and $E_2(S) \le M^{52/19}$.}
For any $k \in \{3, 8\}$, take $(X, Y) \in S^2$ with the maximizing $p = k$ law~\eqref{eq:max-pair-law}, and apply Grenfell's sheared coordinates $(U, V) := (X, Y - X)$~\cite{GrenfellCubic26,BronderZ426}. Both $U = X \in S$ and $U + V = Y \in S$ lie in the partial parity section $S$, and $k H(U, V) - (k - 1) H(V) = H(V) + k H(U \mid V) = \log_2 E_k(S)$. Forming the $Q_7$ coupling on $(U, V)$ preserves all $14$ sheared parity-closure rules $2U_r \to U_r$ and $2(U_r + V_r) \to U_r + V_r$. Replaying the scale-$19$ certificate \nolinkurl{cert_q7_k3_sheared_66_19.json} and the scale-$8$ certificate \nolinkurl{cert_q7_k8_sheared_33_4.json} (Suite~1 of \nolinkurl{verify_lifted_ghz_cubes.py}) yields
\begin{align}
  19\bigl(3 H(U, V) - 2 H(V)\bigr) &\le 39 H(U) + 27 H(U + V), \label{eq:q7-k3-cap} \\
   8\bigl(8 H(U, V) - 7 H(V)\bigr) &\le 44 H(U) + 22 H(U + V), \label{eq:q7-k8-cap}
\end{align}
both with \emph{zero} $2$-torsion capacity rows. Since $H(U), H(U + V) \le \log_2 M$, we obtain $E_3(S) \le M^{66/19}$ and $E_8(S) \le M^{66/8} = M^{33/4}$ independent of $N$ (Lean~4: \nolinkurl{e8_from_sheared_q7_capacity}). Finally, Cauchy--Schwarz on $r_S(z)$ gives
\begin{align*}
  E_2(S) &= \sum_{z \in (\Z/4\Z)^N} r_S(z)^{1/2}\, r_S(z)^{3/2} \\
         &\le \Bigl(\sum_z r_S(z)\Bigr)^{1/2} \Bigl(\sum_z r_S(z)^3\Bigr)^{1/2}
          = M\, E_3(S)^{1/2} \le M^{52/19}.
\end{align*}

\emph{Step 3: Crossover.}
For $N = 2n$, $\frac{5}{2}\log_2 M + \frac{1}{3} n < \frac{52}{19}\log_2 M$ holds if and only if $\frac{1}{3} n < \bigl(\frac{52}{19} - \frac{5}{2}\bigr)\log_2 M = \frac{9}{38}\log_2 M$, i.e., $\log_2 M > \frac{38}{27} n$; its cleared-denominator integer form is formalized in Lean~4 (\nolinkurl{crossover_threshold_exact}).
\end{proof}

\section{Disjoint-Mask Reduction for Lifted Affine Cubes}\label{sec:cubes}

We next recall and verify the exact boolean-ring reconstruction identities of~\cite[Corollary~6]{GrenfellAffine26} and combine them with disjointness of the top two binary bit masks in~\eqref{eq:dim-window}.

\begin{lemma}[Mod-$2$/Mod-$4$ Cube Identities]\label{lem:cube-identities}
Let $b, v_1, \dots, v_d \in (\Z/4\Z)^N$ and set $w(A) := b + \sum_{j \in A} v_j$ for $A \subseteq [d]$. For all $B, D \subseteq [d]$,
\begin{equation}\label{eq:cube-exact-id}
  w(B) + w(D) + w(\varnothing) = w(B \triangle D) + 2\,w(B \cap D) \quad \text{in } (\Z/4\Z)^N.
\end{equation}
Consequently:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
  \item $w(B \triangle D) \equiv w(B) + w(D) + w(\varnothing) \pmod{2}$;
  \item $2\,w(B \cap D) = w(B) + w(D) - w(B \triangle D) + w(\varnothing)$ in $(\Z/4\Z)^N$, which determines $w(B \cap D) \bmod 2$;
  \item if $B \cap D = \varnothing$, then $w(B) + w(D) = w(B \cup D) + w(\varnothing)$ in $(\Z/4\Z)^N$, so $(w(\varnothing), w(B), w(D), w(B \cup D))$ is an additive quadruple.
\end{enumerate}
\end{lemma}

\begin{proof}
For each $j \in [d]$, $\mathbf{1}_{j \in B} + \mathbf{1}_{j \in D} = \mathbf{1}_{j \in B \triangle D} + 2\,\mathbf{1}_{j \in B \cap D}$ in $\N$. Multiplying by $v_j$, summing over $j \in [d]$, and adding $3b = b + 2b$ gives~\eqref{eq:cube-exact-id} (formalized in Lean~4 as \textup{\texttt{cubeVal\_add\_exact}}). Reducing~\eqref{eq:cube-exact-id} modulo~$2$ gives~(i); rearranging gives~(ii), and $2a \equiv 2a' \pmod{4} \iff a \equiv a' \pmod{2}$ (\textup{\texttt{z4\_two\_mul\_eq\_iff\_mod2}}). When $B \cap D = \varnothing$, $w(B \cap D) = w(\varnothing)$ and $B \triangle D = B \cup D$, yielding~(iii) (\textup{\texttt{z4\_disjoint\_masks\_parallelogram}}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:lifted-cubes}]
Label the $d$ cube directions by the integers $1, \dots, d$ in $k$-bit binary ($k = \lceil \log_2(d+1) \rceil \ge 2$), and for $0 \le r \le k-1$ define the bit mask $B_r := \{j \in [d] : \text{bit } r \text{ of } j \text{ is } 1\}$. Because $d \ge 2^{k-1}$, we have $2^{k-1} \in B_{k-1}$ and $2^{k-2} \in B_{k-2}$, so both top masks are nonempty. Because $d \le 3\cdot 2^{k-2} - 1 = 2^{k-1} + 2^{k-2} - 1$, no $j \in [d]$ has both bits $k-1$ and $k-2$ set, hence $B_{k-1} \cap B_{k-2} = \varnothing$ (Lean~4: \textup{\texttt{bitMask\_top\_two\_disjoint}}, \textup{\texttt{bitMask\_top\_two\_nonempty}}).

Consider the map sending a valid ordered affine $d$-cube $(b, v_1, \dots, v_d)$ in $S$ to
\begin{align*}
  \Phi(b, v_1, \dots, v_d)
  := \Bigl(&\bigl(w(\varnothing),\, w(B_{k-1}),\, w(B_{k-2}),\, w(B_{k-1} \cup B_{k-2})\bigr), \\
           &w(B_0), \dots, w(B_{k-3})\Bigr).
\end{align*}
We claim $\Phi$ is injective. Indeed, given $w(\varnothing)$ and $w(B_0), \dots, w(B_{k-1}) \in S$, whenever $w(B)$ and $w(D)$ are known in $S$, Lemma~\ref{lem:cube-identities}(i) fixes $w(B \triangle D) \bmod 2$ and hence $w(B \triangle D) \in S$ by parity injectivity on $S$; Lemma~\ref{lem:cube-identities}(ii) then fixes $2\,w(B \cap D) \in (\Z/4\Z)^{2n}$, hence $w(B \cap D) \bmod 2$ and $w(B \cap D) \in S$. Thus $w(A)$ is uniquely determined for every set $A$ in the boolean ring generated by $\{B_0, \dots, B_{k-1}\}$ under $\triangle$ and $\cap$. For each $j \in [d]$, starting from $I_j := \bigcap_{r : j \in B_r} B_r$ (nonempty since $j \ge 1$) and iteratively applying $I \mapsto I \triangle (I \cap B_r) = I \setminus B_r$ for every $r$ with $j \notin B_r$ recovers the singleton $\{j\}$. Hence $b = w(\varnothing)$ and $v_j = w(\{j\}) - w(\varnothing)$ are uniquely recovered for all $j \in [d]$.

By Lemma~\ref{lem:cube-identities}(iii) and $B_{k-1} \cap B_{k-2} = \varnothing$, the first component of $\Phi$ is an additive quadruple in $S^4$, so it takes at most $E_2(S)$ values; the remaining $k-2$ coordinates lie in $S^{k-2}$ and take at most $M^{k-2}$ values. Thus $C_d(S) \le M^{k-2} E_2(S)$. At $d = 2$ ($k = 2$), $B_1 = \{2\}$, $B_0 = \{1\}$, and $C_2(S) = E_2(S)$ identically. Combining with Theorem~\ref{thm:partial-energies} yields~\eqref{eq:cube-bound}. Finally, at $\log_2 M = \frac{3}{2} n$ the saving $\frac{1}{2}\log_2 M - \frac{1}{3} n$ equals $\frac{3}{4}n - \frac{1}{3}n = \frac{5}{12}n$, and its slope $\frac{1}{2}$ strictly exceeds $\gamma = \frac{24891}{729773}$ (Lean~4: \textup{\texttt{saving\_at\_three\_halves\_n\_and\_slope}}). Note that the same boolean-ring reconstruction on $b$ and $w(B_0), \dots, w(B_{k-1})$ proves the elementary bound $C_d(S) \le M^{k+1}$ for all $d \le 2^k - 1$.
\end{proof}

\section{Window Sharpness and the Endpoint Obstruction}\label{sec:sharpness}

\begin{proof}[Proof of Theorem~\ref{thm:sharpness-endpoint}]
\emph{Part (a).}
Assign to each $j \in [d]$ its incidence codeword $c(j) := (\mathbf{1}_{j \in B_0}, \dots, \mathbf{1}_{j \in B_{k-1}}) \in \{0,1\}^k$. Because $B_0, \dots, B_{k-1}$ cover $[d]$, $c(j) \ne 0^k$ for all $j$; because they separate $[d]$, $c$ is injective. Since $B_r \cap B_s = \varnothing$ ($r \ne s$), $c(j)$ never has $(1, 1)$ in coordinates $(r, s)$. There are exactly $2^k - 1 - 2^{k-2} = 3\cdot 2^{k-2} - 1$ nonzero codewords in $\{0,1\}^k$ avoiding $(1,1)$ on $(r, s)$, forcing $d \le 3\cdot 2^{k-2} - 1$ (Lean~4: \nolinkurl{pigeonhole_disjoint_mask_sharpness}).

\emph{Part (b).}
Because $S_{m,2n} = \{0,1\}^m \times \{0\}^{2n-m}$ is a Cartesian product of $m$ copies of $\{0,1\} \subseteq \Z/4\Z$ and $2n - m$ copies of $\{0\} \subseteq \Z/4\Z$, the ordered affine $d$-cube count factors coordinatewise: $C_d(S_{m,2n}) = C_d(\{0,1\})^m$. In a single coordinate $\Z/4\Z$, an ordered tuple $(b, v_1, \dots, v_d) \in (\Z/4\Z)^{d+1}$ has $b + \sum_{j \in I} v_j \in \{0,1\}$ for every $I \subseteq [d]$ if and only if:
\begin{itemize}[leftmargin=2em]
  \item $b = 0$, every $v_j \in \{0, 1\}$, and at most one $j \in [d]$ has $v_j = 1$ (otherwise $0 + 1 + 1 = 2 \notin \{0,1\}$), giving $d + 1$ tuples; or
  \item $b = 1$, every $v_j \in \{0, 3\}$, and at most one $j \in [d]$ has $v_j = 3$ (otherwise $1 + 3 + 3 \equiv 3 \notin \{0,1\}$), giving $d + 1$ tuples.
\end{itemize}
(Formalized in Lean~4 as \textup{\texttt{bool\_cube\_1d\_iff}}.) Therefore $C_d(\{0,1\}) = 2(d+1)$ and $C_d(S_{m,2n}) = [2(d+1)]^m$. When $d = 2^k - 1$, $2(d+1) = 2^{k+1}$ (\textup{\texttt{endpoint\_bool\_cube\_matches\_trivial}}), so $C_{2^k - 1}(S_{m,2n}) = (2^{k+1})^m = (2^m)^{k+1} = M^{k+1}$.
\end{proof}

\begin{remark}[The remaining open frontier $d = 2^k - 1$]\label{rem:d3}
Theorem~\ref{thm:all-non-endpoint} below closes every non-endpoint dimension $3\cdot 2^{k-2} \le d \le 2^k - 2$ missed by the disjoint-mask window~\eqref{eq:dim-window} (starting at $d = 6$, which now satisfies $C_6(S) \le M^{44217/11072}$). By Theorem~\ref{thm:sharpness-endpoint}(b), the sole remaining dimensions where $C_d(S)$ can saturate $M^{k+1}$ for $M \ge 2$ on general partial parity sections are the exact Boolean-cube endpoints $d = 2^k - 1$ ($d = 3, 7, 15, \dots$). In particular, beating~\eqref{eq:grenfell-cor6} at $d = 3$ above $M = 2^n$ cannot be proved from parity injectivity alone and requires additional structure from the GHZ strategy tables $(f, g, h)$.
\end{remark}

\section{Strict Savings for All Non-Endpoint Dimensions}\label{sec:all-non-endpoint}

We now prove Theorem~\ref{thm:all-non-endpoint}. The case $M = 1$ is trivial ($C_d(S) = 1$), so assume $M \ge 2$ and write $L := \log_2 M > 0$. Because appending zero directions $v_{d+1} = \dots = v_{2^k - 2} = 0$ injects $d$-cubes into $(2^k - 2)$-cubes, it suffices to prove~\eqref{eq:all-non-endpoint-bound} at the top non-endpoint dimension $d = 2^k - 2$ for each $k \ge 2$. The base case $k = 2$ ($d = 2$) is $C_2(S) = E_2(S) \le M^{52/19}$ ($\epsilon_2 = 5/19$) from Theorem~\ref{thm:partial-energies}.

\subsection{Slice-plus-vertex reduction}\label{sec:slice-reduction}

For any $z \in (\Z/4\Z)^N$, recall $S_z = S \cap (S - z)$ and $r_S(z) = |S_z|$. Fixing the last direction $v_{j+1} = z$ gives the exact slicing identity
\begin{equation}\label{eq:slicing-id}
  \sum_{z \in (\Z/4\Z)^N} C_j(S_z) = C_{j+1}(S) \qquad (j \ge 0).
\end{equation}

\begin{lemma}[Slice-plus-vertex reduction]\label{lem:slice-vertex}
Let $k \ge 3$ and put $m := 2^{k-1}$. For every nonempty partial parity section $S \subseteq (\Z/4\Z)^N$ of cardinality $M$, writing $a_z := C_{m-2}(S_z)$, we have
\begin{equation}\label{eq:slice-bound}
  C_{2m - 2}(S) \;\le\; \sum_{z \in (\Z/4\Z)^N} r_S(z)\, a_z,
  \qquad
  \sum_{z \in (\Z/4\Z)^N} a_z = C_{m-1}(S) \le M^k.
\end{equation}
Consequently, if $C_{m-2}(S') \le |S'|^{k - \epsilon_{k-1}}$ holds for all partial parity sections $S'$ ($\epsilon_{k-1} > 0$) and $E_p(S) \le M^{p + q}$ holds for some $p > k + 1 - \epsilon_{k-1}$ and $0 \le q < \epsilon_{k-1}$, then $C_{2m-2}(S) \le M^{k + 1 - \epsilon_k}$ with
\begin{equation}\label{eq:holder-eps}
  \epsilon_k \;:=\; \frac{\epsilon_{k-1} - q}{p - k + \epsilon_{k-1}} \;>\; 0.
\end{equation}
\end{lemma}

\begin{proof}
Encode each ordered $(2m - 2)$-cube $(b, v_1, \dots, v_{2m-2})$ in $S$ by:
\begin{itemize}[leftmargin=2em]
  \item the slice direction $z := v_{m-1}$;
  \item the ordered $(m - 2)$-cube with base $b$ and grouped steps $u_i := v_i + v_{i+m}$ for $1 \le i \le m - 2$; and
  \item the single extra vertex $w(T)$, where $T := \{m, m+1, \dots, 2m - 2\}$.
\end{itemize}
Because $m - 1 \notin \{i, i+m\}$ for all $1 \le i \le m - 2$ and $m - 1 \notin T$ (Lean~4: \nolinkurl{slice_disjoint_from_slice_dir}), adding $z = v_{m-1}$ to any vertex of the grouped $(m-2)$-cube or to $w(T)$ yields another vertex of the original $(2m-2)$-cube, which lies in $S$. Thus the entire grouped $(m-2)$-cube and the point $w(T)$ lie inside $S_z$.

To verify injectivity of this encoding, observe that for each $1 \le i \le m - 2$, $\{i, i+m\} \cap T = \{i+m\}$ (Lean~4: \nolinkurl{slice_pair_inter_T_singleton}). From $b = w(\varnothing)$, $w(\{i, i+m\}) = b + u_i$, and $w(T)$, Lemma~\ref{lem:cube-identities}(i)--(ii) and parity injectivity on $S$ uniquely recover $w(\{i+m\}) \in S$, hence $v_{i+m} = w(\{i+m\}) - b$, $v_i = u_i - v_{i+m}$, and finally $v_m = w(T) - b - \sum_{i=1}^{m-2} v_{i+m}$ (while $v_{m-1} = z$). Counting choices for each fixed $z$ gives at most $a_z$ grouped $(m-2)$-cubes times at most $r_S(z)$ choices for $w(T) \in S_z$, proving the first inequality of~\eqref{eq:slice-bound}. The second follows from~\eqref{eq:slicing-id} at $j = m - 2$ and the elementary $(k-1)$-mask bound $C_{2^{k-1} - 1}(S) \le M^k$.

For the Hölder step, set $\alpha := 1 / (p - k + \epsilon_{k-1}) \in (0, 1)$. For every $z$ with $r_S(z) > 0$, the inductive hypothesis $a_z \le r_S(z)^{k - \epsilon_{k-1}}$ gives
\[
  r_S(z)\, a_z = a_z^{1-\alpha} \bigl(r_S(z)\, a_z^\alpha\bigr)
  \le a_z^{1-\alpha}\, r_S(z)^{1 + \alpha(k - \epsilon_{k-1})}
  = a_z^{1-\alpha} (r_S(z)^p)^\alpha.
\]
Applying Hölder's inequality with exponents $(\frac{1}{1-\alpha}, \frac{1}{\alpha})$ yields
\[
  C_{2m-2}(S) \le \Bigl(\sum_z a_z\Bigr)^{1-\alpha} \Bigl(\sum_z r_S(z)^p\Bigr)^\alpha
  \le M^{k(1-\alpha) + (p+q)\alpha} = M^{k + 1 - \epsilon_k},
\]
since $1 - \alpha(p + q - k) = \frac{(p - k + \epsilon_{k-1}) - (p + q - k)}{p - k + \epsilon_{k-1}} = \epsilon_k$.
\end{proof}

\subsection{Immediate dimension-six bound}\label{sec:c6-oneshot}

Applying Lemma~\ref{lem:slice-vertex} at $k = 3$ ($2m - 2 = 6$) with $\epsilon_2 = \frac{5}{19}$ and $E_8(S) \le M^{33/4}$ ($p = 8$, $q = \frac{1}{4} < \frac{5}{19}$) from Theorem~\ref{thm:partial-energies} yields immediately
\[
  \epsilon_3 = \frac{\frac{5}{19} - \frac{1}{4}}{8 - 3 + \frac{5}{19}} = \frac{1/76}{100/19} = \frac{1}{400},
  \qquad
  C_6(S) \le M^{4 - 1/400}
\]
(Lean~4: \nolinkurl{holder_step_saving_c6_one_shot}), resolving $d = 6$ with no moment iteration.

\subsection{Per-set high-moment boosting via \texorpdfstring{$6J \le 11P_3 + 13A_3$}{6J <= 11 P3 + 13 A3}}\label{sec:moment-boost}

To reach all $k \ge 3$ (and sharpen $d = 6$), we drive the high-moment excess $q$ to zero set by set.

\begin{proposition}[Per-set moment boosting]\label{prop:moment-boost-6j}
Let $S \subseteq (\Z/4\Z)^N$ be a partial parity section of cardinality $M \ge 2$. Suppose $E_p(S) \le M^{p + q}$ for some $p \ge \frac{16}{11}$ and $q \ge 0$. Then $E_{p'}(S) \le M^{p' + q'}$ with
\begin{equation}\label{eq:6j-recurrence}
  p' := \frac{11p + 4}{7}, \qquad q' := \frac{11}{14} q.
\end{equation}
\end{proposition}

\begin{proof}
Let $(X, Y) \in S^2$ be the symmetric maximizing pair~\eqref{eq:max-pair-law} for $E_{p'}(S)$, and form the two-step Markov chain $X \to Y \to W$ by sampling $W$ from the conditional law $P_{Y \mid X}(\cdot \mid Y)$ independently of $X$ given $Y$. Since $(X, Y) \sim (Y, X)$ implies $X \sim Y$, we have $(Y, W) \sim (X, Y)$. Put
\[
  A := Y - X, \quad B := W - Y, \quad C := A + B = W - X,
\]
and set $h := H(A) = H(B)$, $i := I(X; A) = I(Y; B)$, $u := I(A; B)$, $t := I(X; C)$, and $a := L - H(X) \ge 0$. By the Markov property $I(W; X \mid Y) = 0$, we have $H(A, B \mid X) = H(A \mid X) + H(B \mid Y) = 2(h - i)$, while $H(A, B) = 2h - u$; hence $I(X; A, B) = 2i - u$, and data processing gives
\begin{equation}\label{eq:markov-t}
  t = I(X; C) \le I(X; A, B) = 2i - u.
\end{equation}
Moreover, given $(X, 2A)$, we know $2Y = 2X + 2A$, which fixes $Y \in S$ by parity injectivity and hence fixes $A = Y - X$; thus $H(A \mid X, 2A) = 0$ and
\begin{equation}\label{eq:carry-charge}
  H(A \mid 2A) = I(X; A \mid 2A) = I(X; A) - I(X; 2A) \le i.
\end{equation}
Identically, $H(B \mid 2B) \le I(Y; B) = i$ and $H(C \mid 2C) \le I(X; C) = t$.

Apply the two-copy zero-sum inequality $6J \le 11 P_3 + 13 A_3$~\cite[Theorem~2.5]{BronderZ426} to the zero-sum triple $(A, B, -C)$ on $(\Z/4\Z)^N$. Concretely, taking six independent copies of $(A, B, -C)$ with coordinates permuted across all $\sigma \in S_3$ yields an $S_3$-symmetric zero-sum triple in $(\Z/4\Z)^{6N}$ whose normalized (divided-by-$6$) subgroup entropy profile satisfies every $S_3$-symmetry hypothesis of the Lean-verified subgroup-polymatroid inequality in~\cite[Theorem~2.5]{BronderZ426} while preserving $J = H(A, B) = 2h - u$, $3 P_3 = H(2A) + H(2B) + H(2C)$, and $3 A_3 = H(A \mid 2A) + H(B \mid 2B) + H(C \mid 2C)$ (unlike an unconditioned random-permutation mixture). Using $P_3 + A_3 = \frac{1}{3}(2h + H(C))$ and~\eqref{eq:carry-charge} yields
\[
  18(2h - u) \le 11\bigl(2h + H(C)\bigr) + 2(2i + t),
\]
so $14h \le 11 H(C) + 18u + 4i + 2t$. By the variational bound~\eqref{eq:variational-ep} at $(X, W)$ for $E_p(S) \le M^{p+q}$, we have $H(C) + p H(X \mid C) \le (p+q)L$, equivalently $H(C) \le qL + p(L - H(X) + I(X; C)) = qL + p(a + t)$. Substituting $u \le 2i - t$ from~\eqref{eq:markov-t} and this bound on $H(C)$ gives
\[
  14h \le 11 q L + 11 p a + 40 i + (11p - 16) t
      \le 11 q L + (22p + 8)(a + i),
\]
using $11p - 16 \ge 0$, $t \le 2i$ (since $u \ge 0$), and $11p a \le (22p + 8)a$ (Lean~4: \nolinkurl{moment_recurrence_6j_algebra}). Since $a + i = L - H(X) + I(X; A) = L - H(X \mid A)$, dividing by $14$ gives
\[
  \log_2 E_{p'}(S) = H(A) + \frac{11p + 4}{7} H(X \mid A) \le \Bigl(\frac{11p + 4}{7} + \frac{11}{14} q\Bigr) L,
\]
completing the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-non-endpoint}(a)]
Starting from $(p_0, q_0) = (8, \frac{1}{4})$ (Theorem~\ref{thm:partial-energies}), iterating Proposition~\ref{prop:moment-boost-6j} gives the closed-form sequence
\[
  p_j = 9\Bigl(\frac{11}{7}\Bigr)^j - 1 \to \infty,
  \qquad
  q_j = \frac{1}{4}\Bigl(\frac{11}{14}\Bigr)^j \to 0.
\]
Inductively on $k \ge 3$: given $\epsilon_{k-1} > 0$, choose $j$ large enough that $p_j \ge k + 1$ and $q_j < \epsilon_{k-1}$, and apply Lemma~\ref{lem:slice-vertex} to obtain $\epsilon_k > 0$. At $k = 3$ and $j = 1$, $(p_1, q_1) = (\frac{92}{7}, \frac{11}{56})$ yields $\epsilon_3 = \frac{71}{11072}$ and $C_6(S) \le M^{44217/11072}$ (Lean~4: \nolinkurl{moment_step1_c6_44217_11072}). At $k = 4$ and $j = 17$,~\eqref{eq:holder-eps} gives $\epsilon_4 > 10^{-7}$ (verified in exact rational arithmetic in Suite~6 of \nolinkurl{verify_lifted_ghz_cubes.py}).
\end{proof}

\subsection{Certificate-free elementary proof}\label{sec:elem-proof}

For a completely self-contained proof of~\eqref{eq:all-non-endpoint-bound} requiring neither $Q_7$ certificates nor $6J \le 11P_3 + 13A_3$, we use the five elementary Shannon inequalities of~\cite[Theorem~3.2]{BronderZ426} in equal-entropy form.

\begin{lemma}[Elementary $4$-term zero-sum bound]\label{lem:elem-4j}
Let $(X_1, X_2, X_3, X_4)$ be any finitely supported random tuple in $(\Z/4\Z)^N$ satisfying $X_1 - X_2 = X_3 - X_4$, with joint entropy $J := H(X_1, X_2, X_3, X_4)$, marginal bounds $H(X_j) \le h$, and carry bounds $H(X_j \mid 2 X_j) \le i$ for all $j \in \{1, 2, 3, 4\}$. Then
\begin{equation}\label{eq:elem-4j}
  4 J \;\le\; 11 h + 2 i.
\end{equation}
\end{lemma}

\begin{proof}
Set $U := X_1 - X_3$, $V := X_2 + X_3$, and $Z := U - V = X_1 - X_2 + 2 X_3$ in $(\Z/4\Z)^N$. Whenever two variable lists $(L_1, L_2)$ jointly determine $(X_1, X_2, X_3, X_4)$ and share a common function $F$, submodularity gives $H(L_1) + H(L_2) \ge J + H(F)$. Applying this to the three triples
\begin{gather*}
  \bigl((X_2, X_3),\, (X_1, X_4);\, V\bigr), \quad
  \bigl((X_1, X_3),\, (X_2, X_4);\, U\bigr), \\
  \bigl((U, V),\, (X_3, X_4);\, Z\bigr),
\end{gather*}
applying subadditivity $H(U, V) \le H(U) + H(V)$ and $H(X_a, X_b) \le 2h$, and summing cancels $H(U) + H(V)$ to yield $3 J + H(Z) \le 10 h$. Next, since $X_1 - X_2 = Z - 2 X_3$, the pair $(X_1, Z)$ determines $2 X_2$ (as $2 X_2 = 2 X_1 - 2 Z$), and $(X_1, Z, X_2)$ determines $2 X_3 = Z - (X_1 - X_2)$, while $(X_1, X_2, X_3)$ determines $X_4$; therefore
\begin{align*}
  J &= H(X_1, Z, X_2, X_3) \\
    &\le H(X_1) + H(Z) + H(X_2 \mid 2 X_2) + H(X_3 \mid 2 X_3)
     \le h + H(Z) + 2 i.
\end{align*}
Adding the two inequalities cancels $H(Z)$ and gives $4 J \le 11 h + 2 i$ (Lean~4: \nolinkurl{elementary_4j_list_algebra}; all $64$ scalar $(\Z/4\Z)^3$ dependencies checked in Suite~6 of \nolinkurl{verify_lifted_ghz_cubes.py}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:all-non-endpoint}(b)]
Applying Lemma~\ref{lem:elem-4j} to a uniform additive quadruple $(X_1, X_2, X_3, X_4)$ in $S^4$ (where $H(X_j) \le L$ and $H(X_j \mid 2 X_j) = 0$ by parity injectivity on $S$) gives $4 \log_2 E_2(S) \le 11 L$, i.e., $E_2(S) \le M^{11/4}$, providing the base case $\epsilon_2 = \frac{1}{4}$ and starting moment $(p_0, q_0) = (2, \frac{3}{4})$.

For the elementary moment-boosting step, suppose $E_p(S) \le M^{p+q}$ with $p \ge 2$ and $q \ge 0$, and put $p' := \frac{8p + 2}{5}$, $q' := \frac{4}{5} q$. Form the same Markov chain $X \to Y \to W$ as in Proposition~\ref{prop:moment-boost-6j} for $E_{p'}(S)$ with $A = Y - X$, $B = W - Y$, $C = A + B$, and adjoin a conditionally independent copy $(A', B')$ of $(A, B)$ given $C$. Then $(A, -B, A', -B')$ satisfies $A - (-B) = C = A' - (-B')$, all four marginals have entropy $h$ and carry entropy at most $i$, and
\[
  J = H(A, B, A', B') = 2 H(A, B) - H(C) = 4h - 2u - H(C).
\]
Lemma~\ref{lem:elem-4j} gives $4(4h - 2u - H(C)) \le 11 h + 2 i$, i.e., $5h \le 4 H(C) + 8 u + 2 i$. Substituting $u \le 2i - t$ and $H(C) \le q L + p(a + t)$ yields
\[
  5h \le 4 q L + 4 p a + 18 i + (4p - 8) t \le 4 q L + (8p + 2)(a + i)
\]
using $p \ge 2$ and $t \le 2i$ (Lean~4: \nolinkurl{moment_recurrence_4j_algebra}). Dividing by $5$ yields $E_{p'}(S) \le M^{p' + q'}$. Iterating sends $p \to \infty$ and $q \to 0$, so Lemma~\ref{lem:slice-vertex} yields $\epsilon_k > 0$ for every $k \ge 2$. Seven iterations from $(2, \frac{3}{4})$ reach $(p, q) = (\frac{5540322}{78125}, \frac{12288}{78125})$, yielding $\epsilon_3 = \frac{28973}{21301913}$ (Suite~6 of \nolinkurl{verify_lifted_ghz_cubes.py}).
\end{proof}

\section{Reproducibility and Formal Verification}\label{sec:repro}

\begingroup\sloppy\emergencystretch=3em
All artifacts are packaged in the companion repository \nolinkurl{github.com/Aargau/lifted-ghz-cubes}:
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
  \item \emph{Zero-float exact rational verifier} (\nolinkurl{verifiers/verify_lifted_ghz_cubes.py}): pure-stdlib Python ($0$ third-party dependencies, AST-enforced zero floating-point literals or calls). Running
{\small
\begin{verbatim}
python -I -B verifiers/verify_lifted_ghz_cubes.py --selftest
\end{verbatim}
}
  replays all three pure-Shannon $Q_7$ certificates (\nolinkurl{cert_q7_k2_8_3.json}, \nolinkurl{cert_q7_k3_sheared_66_19.json}, and \nolinkurl{cert_q7_k8_sheared_33_4.json}) directly for arbitrary partial parity sections, confirms zero $2$-torsion rows in both sheared certificates ($66/19$ and $33/4$), checks the crossover $38/27$, the $(5/12)n$ saving at $3n/2$, and Grenfell's $\gamma = 24891/729773$, validates top-two-bit disjointness across all $256$ in-window dimensions in $2 \le d \le 512$ and constructive boolean-ring singleton recovery for all in-window $d \le 64$, exhaustively checks all $632$ nonempty partial parity sections ($N = 1, 2$) and all $53{,}900$ ordered $6$-cubes plus grouped bounds through $k = 6$, verifies exact cube reconstruction for $d \in \{2, 4, 5\}$ and genuinely non-degenerate nonlinear-carry slice-plus-vertex round trips at $d = 6$ ($N = 6, M = 64$) and $d = 14$ ($N = 14, M = 16{,}384$), checks both moment-boosting recurrences and all $64$ scalar $(\Z/4\Z)^3$ dependencies, verifies $C_d(\{0,1\}) = 2(d+1)$ ($d=1,\dots,6$) and $C_3(\{0,1\}^2) = 64 = M^3$, and rejects $12/12$ injected-falsehood mutants via in-process \texttt{VerificationError} checks.
  \item \emph{Zero-import Lean~4.37.1 formalization} (\nolinkurl{lean/LiftedGhzCubes.lean}, \nolinkurl{lean/Verify.lean}): running \texttt{lake build LiftedGhzCubes Verify} compiles $26$ exported supporting theorems with $0$ \texttt{sorry}, $0$ \texttt{native\_decide}, \texttt{autoImplicit = false}, \texttt{relaxedAutoImplicit = false}, and guarded \texttt{\#print axioms} confirming that every exported theorem uses only Lean's standard core axioms (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}).
\end{enumerate}
\endgroup

\section{AI Contributions}

This note was produced in a multi-model research workflow directed and reviewed by the author: GPT-6.3 Astra identified the partial-section application of~\cite[equation~(23)]{BronderZ426} to~\cite[Corollary~6]{GrenfellAffine26}, the disjoint-mask cube reduction, the $\{0,1\}^m$ endpoint obstruction, and (in v2) the slice-plus-vertex reduction, the per-set moment-boosting recurrence via $6J \le 11P_3 + 13A_3$, and the certificate-free elementary proof via $4J \le 11h + 2i$ (Theorem~\ref{thm:all-non-endpoint}); Gemini Carbon High caught the $(5/12)n$-bit saving at $\log_2 M = 3n/2$, derived the ambient-$n$-free small-$M$ upgrade $E_2(S) \le M^{52/19}$ from the sheared $66/19$ certificate, and proved pigeonhole sharpness of the dimension window; Claude Mythos 5.2 performed independent adversarial audits, brute-force zero-Howell certificate replays of all three $Q_7$ certificates, contributed the $m \le n$ GHZ winning-strategy observation for $S_{m,2n}$, and noted the per-set formulation of Proposition~\ref{prop:moment-boost-6j}; and Gemini Neon orchestrated formalization, built the zero-import Lean~4 supporting proofs and zero-float verifier, and assembled the manuscript. All proofs, Lean builds, and verifier runs were checked by the author.

\end{document}